\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Odd Perfect Numbers with Equal Non-Special Exponents r-1: Exclusion for Every Odd Prime r<=167 in Lean 4},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11A25, 11Y70},
  pdfkeywords={odd perfect numbers, factor chains, primality certificates, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\usepackage{needspace}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{box_lines}{7}{%
  \ifstrequal{#1}{comp_q_a}{317}{%
  \ifstrequal{#1}{comp_q_b}{2657}{%
  \ifstrequal{#1}{ex_big}{1937102445}{%
  \ifstrequal{#1}{ex_small}{2205}{%
  \ifstrequal{#1}{high_mod1_list}{89, 97, 101, 109, 113, 137, 149, 157}{%
  \ifstrequal{#1}{kanold_cof}{3221}{%
  \ifstrequal{#1}{kanold_phi}{16105}{%
  \ifstrequal{#1}{lean_decls}{3822}{%
  \ifstrequal{#1}{lean_files}{239}{%
  \ifstrequal{#1}{lean_version}{v4.35.0}{%
  \ifstrequal{#1}{lem_cap_den}{64}{%
  \ifstrequal{#1}{lem_cap_num}{117}{%
  \ifstrequal{#1}{lem_cap_terms}{\frac{13}{12}\cdot\frac{3}{2}\cdot\frac{9}{8}}{%
  \ifstrequal{#1}{lem_doubling}{9/8}{%
  \ifstrequal{#1}{lem_pi_min}{13}{%
  \ifstrequal{#1}{lem_x}{1/9}{%
  \ifstrequal{#1}{low_mod1_list}{5, 13, 17, 29, 37, 41, 53, 61, 73}{%
  \ifstrequal{#1}{main_claims}{3}{%
  \ifstrequal{#1}{main_cond}{1}{%
  \ifstrequal{#1}{main_lean}{3}{%
  \ifstrequal{#1}{main_witnessed}{2}{%
  \ifstrequal{#1}{max_digits}{8661}{%
  \ifstrequal{#1}{mpdec_digits}{200{,}000}{%
  \ifstrequal{#1}{n_branches}{370}{%
  \ifstrequal{#1}{n_cert_files}{18}{%
  \ifstrequal{#1}{n_checker_runs}{36}{%
  \ifstrequal{#1}{n_checkers}{3}{%
  \ifstrequal{#1}{n_compared}{8}{%
  \ifstrequal{#1}{n_coprime_pairs}{1{,}522{,}393}{%
  \ifstrequal{#1}{n_direct_kernel}{19}{%
  \ifstrequal{#1}{n_entries}{33{,}099}{%
  \ifstrequal{#1}{n_exact_named}{106}{%
  \ifstrequal{#1}{n_external}{16}{%
  \ifstrequal{#1}{n_high_mod1}{8}{%
  \ifstrequal{#1}{n_kernel}{22}{%
  \ifstrequal{#1}{n_large_primes}{1655}{%
  \ifstrequal{#1}{n_low_mod1}{9}{%
  \ifstrequal{#1}{n_low_mod3}{11}{%
  \ifstrequal{#1}{n_odd_primes}{38}{%
  \ifstrequal{#1}{n_parent_steps}{16{,}036}{%
  \ifstrequal{#1}{n_printed}{9}{%
  \ifstrequal{#1}{n_remaining}{29}{%
  \ifstrequal{#1}{n_submitted}{20}{%
  \ifstrequal{#1}{next_beta}{86}{%
  \ifstrequal{#1}{next_prime}{173}{%
  \ifstrequal{#1}{next_weight}{174}{%
  \ifstrequal{#1}{r3_half61}{31}{%
  \ifstrequal{#1}{r3_q127}{127}{%
  \ifstrequal{#1}{r3_q13}{13}{%
  \ifstrequal{#1}{r3_q19}{19}{%
  \ifstrequal{#1}{r3_q3169}{3169}{%
  \ifstrequal{#1}{r3_q331}{331}{%
  \ifstrequal{#1}{r3_q61}{61}{%
  \ifstrequal{#1}{r3_q97}{97}{%
  \ifstrequal{#1}{refs_read}{16 of 17}{%
  \ifstrequal{#1}{rho_iters}{1024}{%
  \ifstrequal{#1}{tb_claims}{10}{%
  \ifstrequal{#1}{tb_kernel_claims}{6}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{box_lines}{seven}{%
  \ifstrequal{#1}{comp_q_a}{three hundred seventeen}{%
  \ifstrequal{#1}{comp_q_b}{two thousand six hundred fifty-seven}{%
  \ifstrequal{#1}{ex_small}{two thousand two hundred five}{%
  \ifstrequal{#1}{kanold_cof}{three thousand two hundred twenty-one}{%
  \ifstrequal{#1}{kanold_phi}{sixteen thousand one hundred five}{%
  \ifstrequal{#1}{lean_decls}{three thousand eight hundred twenty-two}{%
  \ifstrequal{#1}{lean_files}{two hundred thirty-nine}{%
  \ifstrequal{#1}{lem_cap_den}{sixty-four}{%
  \ifstrequal{#1}{lem_cap_num}{one hundred seventeen}{%
  \ifstrequal{#1}{lem_pi_min}{thirteen}{%
  \ifstrequal{#1}{main_claims}{three}{%
  \ifstrequal{#1}{main_cond}{one}{%
  \ifstrequal{#1}{main_lean}{three}{%
  \ifstrequal{#1}{main_witnessed}{two}{%
  \ifstrequal{#1}{max_digits}{eight thousand six hundred sixty-one}{%
  \ifstrequal{#1}{mpdec_digits}{two hundred thousand}{%
  \ifstrequal{#1}{n_branches}{three hundred seventy}{%
  \ifstrequal{#1}{n_cert_files}{eighteen}{%
  \ifstrequal{#1}{n_checker_runs}{thirty-six}{%
  \ifstrequal{#1}{n_checkers}{three}{%
  \ifstrequal{#1}{n_compared}{eight}{%
  \ifstrequal{#1}{n_direct_kernel}{nineteen}{%
  \ifstrequal{#1}{n_entries}{thirty-three thousand ninety-nine}{%
  \ifstrequal{#1}{n_exact_named}{one hundred six}{%
  \ifstrequal{#1}{n_external}{sixteen}{%
  \ifstrequal{#1}{n_high_mod1}{eight}{%
  \ifstrequal{#1}{n_kernel}{twenty-two}{%
  \ifstrequal{#1}{n_large_primes}{one thousand six hundred fifty-five}{%
  \ifstrequal{#1}{n_low_mod1}{nine}{%
  \ifstrequal{#1}{n_low_mod3}{eleven}{%
  \ifstrequal{#1}{n_odd_primes}{thirty-eight}{%
  \ifstrequal{#1}{n_parent_steps}{sixteen thousand thirty-six}{%
  \ifstrequal{#1}{n_printed}{nine}{%
  \ifstrequal{#1}{n_remaining}{twenty-nine}{%
  \ifstrequal{#1}{n_submitted}{twenty}{%
  \ifstrequal{#1}{next_beta}{eighty-six}{%
  \ifstrequal{#1}{next_prime}{one hundred seventy-three}{%
  \ifstrequal{#1}{next_weight}{one hundred seventy-four}{%
  \ifstrequal{#1}{r3_half61}{thirty-one}{%
  \ifstrequal{#1}{r3_q127}{one hundred twenty-seven}{%
  \ifstrequal{#1}{r3_q13}{thirteen}{%
  \ifstrequal{#1}{r3_q19}{nineteen}{%
  \ifstrequal{#1}{r3_q3169}{three thousand one hundred sixty-nine}{%
  \ifstrequal{#1}{r3_q331}{three hundred thirty-one}{%
  \ifstrequal{#1}{r3_q61}{sixty-one}{%
  \ifstrequal{#1}{r3_q97}{ninety-seven}{%
  \ifstrequal{#1}{rho_iters}{one thousand twenty-four}{%
  \ifstrequal{#1}{tb_claims}{ten}{%
  \ifstrequal{#1}{tb_kernel_claims}{six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{refs_read}{16 of 17}{%
  \textbf{[MISSING RATIO: #1]}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{certs_table_rows}{%
$79$ & $39$ & $13$ & $27$ & $81$ & $80$ & $68$ & $934$ & \texttt{6578ee03883b} \\
$83$ & $41$ & $12$ & $29$ & $86$ & $84$ & $39$ & $948$ & \texttt{36498927f72f} \\
$89$ & $44$ & $17$ & $30$ & $92$ & $90$ & $84$ & $1393$ & \texttt{a1bcf4a570d6} \\
$97$ & $48$ & $15$ & $32$ & $98$ & $98$ & $62$ & $976$ & \texttt{8331c45f7ef1} \\
$101$ & $50$ & $15$ & $33$ & $102$ & $102$ & $46$ & $1293$ & \texttt{bb32418e1dc0} \\
$103$ & $51$ & $14$ & $35$ & $105$ & $104$ & $54$ & $1763$ & \texttt{a345a7a339e7} \\
$107$ & $53$ & $17$ & $36$ & $108$ & $108$ & $57$ & $4280$ & \texttt{c005940430f8} \\
$109$ & $54$ & $22$ & $38$ & $112$ & $110$ & $185$ & $6503$ & \texttt{9854722fb0ca} \\
$113$ & $56$ & $13$ & $37$ & $116$ & $114$ & $69$ & $1105$ & \texttt{df12ad2f410d} \\
$127$ & $63$ & $21$ & $43$ & $130$ & $128$ & $82$ & $1811$ & \texttt{d7541843d563} \\
$131$ & $65$ & $26$ & $44$ & $133$ & $132$ & $129$ & $7761$ & \texttt{fc6c886b0717} \\
$137$ & $68$ & $25$ & $47$ & $139$ & $138$ & $88$ & $2120$ & \texttt{0dfecfdb5a9f} \\
$139$ & $69$ & $24$ & $46$ & $140$ & $140$ & $90$ & $7721$ & \texttt{2358ed76a1db} \\
$149$ & $74$ & $23$ & $49$ & $150$ & $150$ & $87$ & $8661$ & \texttt{4b6a8f82cde1} \\
$151$ & $75$ & $23$ & $52$ & $153$ & $152$ & $87$ & $2113$ & \texttt{52c5cc297d6e} \\
$157$ & $78$ & $25$ & $52$ & $159$ & $158$ & $137$ & $2113$ & \texttt{5d7aafe1286f} \\
$163$ & $81$ & $32$ & $55$ & $164$ & $164$ & $134$ & $2576$ & \texttt{c30532bccc67} \\
$167$ & $83$ & $33$ & $56$ & $169$ & $168$ & $157$ & $2456$ & \texttt{4b732e684316} \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Odd Perfect Numbers with Equal Non-Special...]{Odd Perfect Numbers with Equal Non-Special Exponents $r-1$: Exclusion for Every Odd Prime $r\le167$ in Lean~4}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 (2 witnessed, 1 conditional (instance requires counterexample to odd perfect numbers with prime exponents odd or r-1)) with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/odd-perfect-equal-exponents}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For each of the 38 odd primes $r\le167$, we exclude odd perfect numbers whose non-special prime divisors all have exponent $r-1$. Each non-special prime divisor congruent to $1$ modulo $r$ contributes one factor $r$ to the divisor sum, which has only $r-1$ such factors; certificates record divisor chains that force more such primes. Lean~4 checks every certificate in the kernel and proves the exclusion for $3\le r\le83$ and $89\le r\le167$. It also proves that no odd prime $r$ has odd exponent in an odd perfect number whose prime exponents are each odd or equal to $r-1$. This statement constrains a hypothetical counterexample: it is vacuous if no such odd perfect number exists, Lean proves its hypotheses satisfiable exactly when one exists, and whether one exists is open. So 3 of 3 main results are proved in Lean, 2 with witnessed hypotheses and 1 conditional in this sense. For $79\le r\le167$, three exact-arithmetic Python checkers replay the 18 certificates. Odd perfect number existence remains open. Companion page and archive: \url{https://mathdiscoveries.org/results/odd-perfect-equal-exponents}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A number is perfect when it equals the sum of its divisors other than
itself, as $6=1+2+3$ does. Every perfect number known is even, and
nobody knows whether an odd one exists, although an odd perfect number
would have to exceed $10^{1500}$~\cite{ochemrao2012} and have at least
$10$ distinct prime factors~\cite{nielsen2015}. Write $\sigma(n)$ for
the sum of all divisors of $n$, so that $n>0$ is perfect exactly when
$\sigma(n)=2n$, and $v_q(n)$ for the exponent of the prime $q$ in $n$.
Euler showed that an odd perfect number has the form
$N=\pi^{\alpha}m^{2}$ with $\pi$ prime, $\pi\nmid m$ and
$\pi\equiv\alpha\equiv 1\pmod 4$; we call $\pi$ the \emph{special prime}.
A line of papers asks what happens when all the other exponents are
equal, $v_q(N)=2\beta$ for every prime $q\ne\pi$ dividing $N$. When
$r=2\beta+1$ is prime, the cases $r=3,5,7,11$ were settled by
Steuerwald~\cite{steuerwald1937}, Kanold~\cite{kanold1941},
Hagis and McDaniel~\cite{hagismcdaniel1972} and McDaniel and
Hagis~\cite{mcdanielhagis1975}, and $r=13,17,23,29,37$ by Cohen and
Williams~\cite{cohenwilliams1985} (Table~\ref{tab:prior}). This paper
settles every odd prime $r\le 167$.

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Prime $r\le 167$ excluded by results located in the works
  examined (Section~\ref{sec:prior}).}
\label{tab:prior}
{\sffamily\fontsize{7.8}{9.6}\selectfont
\begin{tabular}{@{}lll@{}}
\toprule
$r$ & $\beta$ & source \\
\midrule
$3$ & $1$ & Steuerwald 1937~\cite{steuerwald1937} \\
$5$ & $2$ & Kanold 1941~\cite{kanold1941} \\
$7$ & $3$ & Hagis, McDaniel 1972~\cite{hagismcdaniel1972} \\
$11$ & $5$ & McDaniel, Hagis 1975~\cite{mcdanielhagis1975} \\
$13,17,23,29,37$ & $6,8,11,14,18$ & Cohen, Williams 1985~\cite{cohenwilliams1985} \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/discovery_architecture.png}
  \caption{Each mark is one prime parameter. The main theorems
    give the non-special property and the two exclusion ranges.
    The supporting propositions identify which divisors a candidate must
    contain and which congruence holds for every odd prime.}
  \label{fig:architecture}
\end{figure}

\begin{highlightbox}
\begin{theorem}[$r$ is never special]\label{thm:kanold}
  Let $r\ge 3$ be a prime, and let $N$ be an odd perfect number such
  that every prime $q$ dividing $N$ has $v_q(N)$ odd or $v_q(N)=r-1$.
  Then $v_r(N)$ is not odd.
\end{theorem}
\end{highlightbox}

Kanold proved the stronger congruence $\pi\equiv1\pmod r$ when all
non-special exponents plus one are positive powers of the same prime
$r$ (Section IV of~\cite{kanold1941}). In our setting a congruence for
the divisor sum gives a short proof that $r$ cannot be the special prime.
Theorem~\ref{thm:kanold} constrains a hypothetical counterexample: it is
vacuously true if no odd perfect number has every prime exponent odd or
equal to $r-1$; Lean proves
(\texttt{Opn.\allowbreak{}Sanity.\allowbreak{}cond\_\allowbreak{}not\penalty5000{}Special\_\allowbreak{}of\_\allowbreak{}prime}) that its hypotheses are
satisfiable for some prime $r\ge3$ exactly when the open problem
\texttt{Opn\penalty5000{}Challenge.\allowbreak{}No\penalty5000{}Odd\penalty5000{}Perfect\penalty5000{}Odd\penalty5000{}Or\penalty5000{}Equal\penalty5000{}Prime\penalty5000{}Pred} fails; and that
problem remains open.

\begin{highlightbox}
\begin{theorem}[The cases $3\le r\le 83$]\label{thm:kernel}
Let $r$ be a prime with $3\le r\le 83$. There is no odd perfect number $N$ for which some prime $\pi$ has the property that every prime $q\ne\pi$ dividing $N$ satisfies $v_q(N)=r-1$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[The cases $89\le r\le 167$]\label{thm:main167}
  Let $r$ be a prime with $89\le r\le 167$. There is no odd perfect
  number $N$ for which some prime $\pi$ has the property that every
  prime $q\ne\pi$ dividing $N$ satisfies $v_q(N)=r-1$.
\end{theorem}
\end{highlightbox}

The first interval contains \val{n_kernel} odd primes and the second
\val{n_external} (Figure~\ref{fig:architecture}). The witness $\pi$ need only be prime, and
Lemma~\ref{lem:forced} shows that it coincides with Euler's special prime
under the odd-perfect hypothesis. The Lean kernel checks a certificate
for each of these primes and proves both theorems.

McDaniel and Hagis bound the number of non-special primes in a residue
class~\cite{mcdanielhagis1975}, and Cohen and Williams turn that bound
into exclusions by following divisors of geometric
sums~\cite{cohenwilliams1985}. Let $q\ne\pi$ be a prime divisor of $N$.
Then $v_q(N)=r-1$, so $q$ contributes the factor
$\Phi(q)=\sigma(q^{r-1})=1+q+\cdots+q^{r-1}$ to $\sigma(N)$, and
$\Phi(q)$ divides $N$ (Lemma~\ref{lem:forced}); every prime factor of
$\Phi(q)$ other than $r$ is congruent to $1$ modulo $r$. Each such
non-special prime divisor $q\equiv 1\pmod r$ of $N$ contributes exactly
one factor $r$ to $\sigma(N)=2N$, while $r$ itself divides $N$ exactly
$r-1$ times, so $N$ has at most $r-1$ non-special prime divisors
congruent to $1$ modulo $r$ (Proposition~\ref{prop:count}), and a
factor chain forcing $r$ of them rules the case out. The box runs
the main case of the $r=3$ certificate (Steuerwald's case), in
which $\pi$ is none of $3,\val{r3_q13},\val{r3_q61},\val{r3_q97}$; its
lower bound contradicts Proposition~\ref{prop:count};
Section~\ref{sec:proofs} completes the three other cases.

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: the main case of the $r=3$ certificate\ }},
  labelposition=topline
]
def phi(q):
    return q*q + q + 1
assert phi(3) == 13 and phi(13) == 3 * 61
assert phi(61) == 3 * 13 * 97 and phi(97) == 3 * 3169
forced = {13, 61, 97, 3169}
assert all(q % 3 == 1 for q in forced)
print(len(forced) - 1, '>', 3 - 1)
\end{Verbatim}
\end{paperbox}

The argument proceeds in a fixed order. First,
Section~\ref{sec:setup} fixes the exact predicates, and
Section~\ref{sec:proofs} proves the counting obstruction, the soundness of
certificates, and a divisor forced for every parameter. Second,
Section~\ref{sec:computation} describes the finite data and the replays
that check them. Third, Section~\ref{sec:trust-boundary} records which
statements have kernel proofs, and Section~\ref{sec:prior} compares the
argument with prior work.

\section{Definitions, Notation, and Setup}\label{sec:setup}

All numbers are natural numbers. For natural numbers $n$ and $q$,
$v_q(n)$ is Mathlib's \texttt{n.\allowbreak{}factorization q}: for $n>0$ and $q$
prime it is the usual exponent of $q$ in $n$, and it is $0$ whenever
$n=0$ or $q$ is not prime, so $v_1(n)=0$ for every $n$ although $1$
divides every positive integer. The main results apply $v_q$ only to a
perfect number, which is positive. Mathlib calls $n$ perfect when $n>0$
and the divisors of $n$ below $n$ add up to $n$; for $n>0$ this is
$\sigma(n)=2n$.

\Needspace{6\baselineskip}
\begin{definition}\label{def:setup}
  Let $r$ and $N$ be natural numbers.
  \begin{enumerate}
    \item $N$ has \emph{equal exponents $r-1$} when there is a prime
      $\pi$ such that every prime $q\ne\pi$ dividing $N$ has
      $v_q(N)=r-1$ (\texttt{EqualExponents r N}).
    \item $r$ is \emph{not special} when every odd perfect $N$ whose
      prime divisors $q$ each have $v_q(N)$ odd or $v_q(N)=r-1$ has
      $v_r(N)$ not odd (\texttt{NotSpecial r}).
    \item For a natural number $q$, $\Phi_r(q)=\sum_{0\le j<r}q^{j}$, written $\Phi(q)$ when $r$ is fixed: the empty sum $0$ when $r=0$, and $1+q+\cdots+q^{r-1}$ when $r\ge 1$.
      The Lean checker's \texttt{T2.phi~r~q} is defined through $r-1$, so \texttt{T2.\allowbreak{}phi~0~q~=~1}; for $r\ge 1$ it equals $\Phi_r(q)$
      (\texttt{T2.phi\_eq}). The two differ only at $r=0$, which no main theorem admits.
  \end{enumerate}
\end{definition}

The subtraction $r-1$ is the truncated subtraction of natural numbers;
every main theorem statement assumes $r\ge 3$, where it is exact (the
internal helper \texttt{Opn.\allowbreak{}geom\_\allowbreak{}gt} admits $r=2$). Neither definition
asks that $\pi$ divide $N$ or that $\pi\equiv 1\pmod 4$. The library
proves three small facts that show what the predicates mean, each
witnessing one predicate only: $\val{ex_small}=3^{2}\cdot 5\cdot 7^{2}$
satisfies \texttt{EqualExponents 3} and $3^{18}\cdot 5=\val{ex_big}$
satisfies \texttt{EqualExponents 19}, both with $\pi=5$, while $6$
satisfies \texttt{Nat.Perfect}. None of these numbers is both odd and
perfect; whether an odd perfect number exists is open, so
\texttt{NotSpecial r} and the main theorems may hold vacuously
(documented in Section~3 of the Companion Verification Dossier, whose
Table~1 also lists the closed kernel checks
\texttt{Opn\penalty5000{}Certs.\allowbreak{}beta1\penalty5000{}Cert\_\allowbreak{}checked} for $r=3$ and
\texttt{Opn\penalty5000{}Certs.\allowbreak{}cert5\_\allowbreak{}checked} for $r=5$, whose flag marks the
$r\equiv 1\pmod 4$ use of Theorem~\ref{thm:kanold}). These instantiate
the checker at a fixed $r$ and are not witnesses for $N$. Throughout Section~\ref{sec:proofs}, $r$
is an odd prime and $\mathrm{H}(r)$ is the hypothesis: \emph{$N$ is odd
and perfect, and $N$ has equal exponents $r-1$ with the prime $\pi$.}

\section{Proof of the Main Results}\label{sec:proofs}

\subsection{Divisor sums and forced divisors}

\begin{lemma}[Values of $\Phi$]\label{lem:phi}
  Let $r$ be an odd prime and $q\ge 2$ an integer.
  \begin{enumerate}
    \item[(a)] Every prime $s$ dividing $\Phi(q)$ is $r$ or is congruent
      to $1$ modulo $r$.
    \item[(b)] If $q\equiv 1\pmod r$, then $\Phi(q)\equiv r\pmod{r^{2}}$;
      otherwise $r\nmid\Phi(q)$.
    \item[(c)] $\Phi(q)>q^{r-1}$, $\gcd(\Phi(q),q)=1$, and $\Phi(q)$ is odd
      when $q$ is odd.
  \end{enumerate}
\end{lemma}

\begin{proof}
(a) $s$ divides $q^{r}-1=(q-1)\Phi(q)$, so $s\nmid q$ and the order $d$
of $q$ modulo $s$ divides $r$. If $d=r$, then $r$ divides $s-1$ by
Fermat's theorem. If $d=1$, then $q\equiv 1\pmod s$, so
$\Phi(q)\equiv r\pmod s$ and $s=r$. (b) If $q=1+rm$, then
$q^{j}\equiv 1+jrm\pmod{r^{2}}$, so
$\Phi(q)\equiv r+rm\cdot r(r-1)/2\equiv r\pmod{r^{2}}$, since $(r-1)/2$ is
an integer. If $r\mid q$, then $\Phi(q)\equiv 1\pmod r$. Otherwise
$(q-1)\Phi(q)=q^{r}-1\equiv q-1\not\equiv 0\pmod r$. (c) $\Phi(q)$ is
$q^{r-1}$ plus positive terms, is $\equiv 1\pmod q$, and for
odd $q$ is a sum of $r$ odd numbers.
\end{proof}

\begin{lemma}[Forced divisors]\label{lem:forced}
  Assume $\mathrm{H}(r)$. Then $\pi$ divides $N$ to an odd exponent
  $\alpha$, $\pi\equiv\alpha\equiv 1\pmod 4$, $\Phi(q)$ divides $N$ for
  every prime $q\ne\pi$ dividing $N$, and $(\pi+1)/2$ divides $N$.
\end{lemma}

\begin{proof}
If $\pi\nmid N$, every exponent of $N$ is $r-1$, which is even, so
$\sigma(N)$ is a product of odd numbers and cannot equal $2N$. So
$\pi\mid N$, and by Euler's theorem (see~\cite{fno2012} for a
modern statement) the unique prime with an odd exponent is $\pi$, with
$\pi\equiv\alpha\equiv 1\pmod 4$. Since $\sigma$ is multiplicative,
$2N=\sigma(\pi^{\alpha})\prod_{q}\Phi(q)$, and each $\Phi(q)$ is odd by
Lemma~\ref{lem:phi}(c), so it divides $N$. As $\alpha$ is odd,
$\sigma(\pi^{\alpha})=(1+\pi)(1+\pi^{2}+\cdots+\pi^{\alpha-1})$, so $\pi+1$
divides $2N$ and $(\pi+1)/2$ divides $N$.
\end{proof}

\begin{lemma}[$r$ divides $N$]\label{lem:rdivN}
  Assume $\mathrm{H}(r)$. Then $r$ divides $N$.
\end{lemma}

\begin{proof}
Kanold's fourth-power theorem implies this divisibility
(Section III of~\cite{kanold1941}); we give a direct proof. Suppose
$r\nmid N$ and list the primes $q\ne\pi$ dividing $N$ as
$q_1<\cdots<q_t$, with $t\ge 1$ because $N$ is not a prime power
(as $(p-1)\sigma(p^k)=p^{k+1}-1<2(p-1)p^k$ for odd $p$). No
$q_i$ is congruent to $1$ modulo $r$, for otherwise $r\mid\Phi(q_i)\mid N$
by Lemmas~\ref{lem:phi}(b) and~\ref{lem:forced}. So every prime factor of
$\Phi(q_i)$ is congruent to $1$ modulo $r$, divides $N$, and is no $q_j$;
it is $\pi$. Hence $\pi\equiv 1\pmod r$ and $\Phi(q_i)=\pi^{a_i}$ with
$a_i\ge 1$ for each $i$.

We claim $q_{i+1}>q_i^{\,r-1}$. Put $P=\pi^{a_i}=\Phi(q_i)$. Since $\Phi$
increases, $a_i<a_{i+1}$, so $P$ divides $\Phi(q_{i+1})$ and hence
$q_{i+1}^{\,r}-1$; also $P$ divides $q_i^{\,r}-1$. Neither $q_i$ nor
$q_{i+1}$ is $1$ modulo $P$: $1<q_i<P$, and $q_{i+1}\equiv 1\pmod\pi$
would give $\Phi(q_{i+1})\equiv r\pmod\pi$, so $\pi\mid r$, which is false.
The units modulo the odd prime power $P$ form a cyclic group whose order
is divisible by $r$, so its elements of order $r$ are exactly
$q_i,q_i^{2},\dots,q_i^{\,r-1}$ modulo $P$. Hence
$q_{i+1}\equiv q_i^{\,j}\pmod P$ for some $1\le j\le r-1$. As
$0<q_i^{\,j}\le q_i^{\,r-1}<P$ (Lemma~\ref{lem:phi}(c)) and
$q_{i+1}\ne q_i^{\,j}$ (as $q_{i+1}$ is prime and $q_{i+1}\ne q_i$), we get $q_{i+1}\ge q_i^{\,j}+P>q_i^{\,r-1}$.

Since $q_1\ge3$ and $q_{i+1}>q_i^2$, we have $q_i-1\ge 9^{2^{i-2}}$ for
$i\ge2$, and $\pi\equiv1$ modulo both $4$ and $r$ gives
$\pi\ge4r+1\ge\val{lem_pi_min}$. Put $x=\val{lem_x}$. For every integer
$k\ge0$, repeated difference of squares gives
\[
 (1-x)\prod_{j=0}^{k-1}(1+x^{2^j})=1-x^{2^k}.
\]
At $k=t-1$ the product bounds $\prod_{i=2}^t q_i/(q_i-1)$ by
$\val{lem_doubling}$, including the empty product. For every prime power
the divisor-sum ratio is strictly less than $p/(p-1)$, and multiplying
the bounds yields
\[
 2=\frac{\sigma(N)}{N}<\val{lem_cap_terms}
 =\frac{\val{lem_cap_num}}{\val{lem_cap_den}}<2.
\]
\end{proof}

The Lean theorem \texttt{Opn.r\_dvd} proves Lemma~\ref{lem:rdivN} with
the same hypotheses: $N$ odd and perfect, $\pi$ and $r$ prime with
$r\ge 3$, and $v_q(N)=r-1$ for every prime $q\ne\pi$ dividing $N$.

\subsection{Proof of Theorem~\ref{thm:kanold}}

Let $N$ be as in Theorem~\ref{thm:kanold} and suppose $v_r(N)=a$ is odd.
If two primes had odd exponents, each would contribute an even factor
$\sigma(p^{k})$ and $4$ would divide $\sigma(N)=2N$ with $N$ odd; so $r$
is the only one, and every other prime $q\mid N$ has $v_q(N)=r-1$. For a
number $x$ write $x'$ for $x$ with every factor $r$ removed. Then
$2N'=\sigma(N)'=\sigma(r^{a})'\prod_q\Phi(q)'$. Now
$\sigma(r^{a})\equiv 1\pmod r$, and $\Phi(q)'\equiv 1\pmod r$ for each $q$:
when $q\equiv 1\pmod r$ by Lemma~\ref{lem:phi}(b), since then
$\Phi(q)=r\cdot u$ with $u\equiv 1\pmod r$, and otherwise because
$(q-1)\Phi(q)=q^{r}-1\equiv q-1\pmod r$. So the right side is $1$ modulo
$r$, while the left side is $2\prod_q q^{\,r-1}\equiv 2\pmod r$ by
Fermat's theorem. Hence $r\mid 1$, a contradiction. For example, with
$r=5$ and $q=11$, $\Phi(11)=\val{kanold_phi}=5\cdot\val{kanold_cof}$ and
$\val{kanold_cof}\equiv 1\pmod 5$. The Lean declaration
\texttt{Opn.\allowbreak{}not\penalty5000{}Special\_\allowbreak{}of\_\allowbreak{}prime} proves
Theorem~\ref{thm:kanold} along these lines.
\hfill\qedsymbol

\subsection{The count}

\begin{proposition}[At most $r-1$]\label{prop:count}
  Assume $\mathrm{H}(r)$. Then $v_r(N)=r-1$, and at most $r-1$ primes
  $q\ne\pi$ dividing $N$ are congruent to $1$ modulo $r$.
\end{proposition}

\begin{proof}
The bound is the case $Q=r$ of the lemma on pp.~25--26
of McDaniel and Hagis~\cite{mcdanielhagis1975}, and Yamada gives the
prime-power version in Lemma~3.1 of~\cite{yamada2005}. Here the
valuation also identifies the entire possible slack. By
Lemma~\ref{lem:rdivN}, $r\mid N$, and by Lemma~\ref{lem:forced} and
Theorem~\ref{thm:kanold}, $r\ne\pi$, so $v_r(N)=r-1=v_r(2N)$. By
Lemma~\ref{lem:phi}(b) each prime $q\ne\pi$ with $q\equiv 1\pmod r$ gives
$v_r(\Phi(q))=1$. Since $2N=\sigma(\pi^{\alpha})\prod_q\Phi(q)$, the number
of such $q$ is exactly $r-1-v_r(\sigma(\pi^\alpha))$.
\end{proof}

\subsection{Certificates and their soundness}

\begin{definition}[Certificate]\label{def:cert}
  A \emph{certificate} for an odd prime $r$ is a finite list of cases.
  Exactly one is the \emph{main case}; every other case names a prime
  $p$ and assumes $\pi=p$, while the main case assumes that $\pi$ is
  none of its parents. A case lists \emph{parents} in order, each with a
  reason, and \emph{counted numbers}, each an integer $m\ge 2$ with a
  count $1$ or $2$. The certificate must satisfy:
  \begin{enumerate}
    \item[(P)] every parent is prime, by trial division below $10^{6}$
      and above it by a Pocklington certificate;
    \item[(S)] every parent $q$ is $r$, or divides $\Phi(q')$ for an
      earlier parent $q'$ of the same case, or, in a case $\pi=p$,
      divides $(p+1)/2$; and no parent of a case $\pi=p$ is $p$;
    \item[(C)] every counted number $m$ either divides $\Phi(q)$ for a
      parent $q$ with $r\nmid m$, or is a parent with $m\equiv 1\pmod r$;
      a count $2$ comes with a Fermat witness $1<a<m$ with
      $a^{m-1}\not\equiv 1\pmod m$ and $m$ not a prime power; the
      counted numbers of a case are pairwise coprime;
    \item[(T)] the counts of a case add to at least $r+1$, or, in a case
      $\pi=p$ whose counted numbers are all coprime to $p$, to at
      least $r$;
    \item[(E)] for every parent $q\ne r$ of the main case with
      $q\equiv 1\pmod 4$ there is a case $\pi=q$.
  \end{enumerate}
\end{definition}

\begin{theorem}[Soundness]\label{thm:soundness}
  If a certificate for an odd prime $r$ satisfies (P), (S), (C), (T)
  and (E), then no $N$ satisfies $\mathrm{H}(r)$.
\end{theorem}

\begin{proof}
Suppose $N$ satisfies $\mathrm{H}(r)$. By Lemma~\ref{lem:rdivN} and
Theorem~\ref{thm:kanold}, $r\mid N$ and $r\ne\pi$. If $\pi$ is not a
parent of the main case, the main case's assumption holds; otherwise
$\pi$ is a main-case parent with $\pi\equiv 1\pmod 4$ and $\pi\ne r$, so
by (E) some case $\pi=q$ holds. In the case that holds, induction along
the parents shows each is a prime dividing $N$ other than $\pi$: by (P),
by the case's assumption, and by (S) with Lemma~\ref{lem:forced}. Each
counted number $m$ then divides $N$, and its prime factors are congruent
to $1$ modulo $r$, by Lemma~\ref{lem:phi}(a) or because $m$ is such a
parent. A count of $2$ is honest: a Fermat witness shows that $m$ is
not prime, and a composite number that is not a prime power has two
distinct prime factors. By coprimality (C), $N$ has at least as many
distinct prime factors congruent to $1$ modulo $r$ as the counts add to.
By (T) that is $r+1$, of which at most one is $\pi$, or $r$ none of
which is $\pi$. Either way $N$ has $r$ such primes other than $\pi$,
against Proposition~\ref{prop:count}.
\end{proof}

\paragraph{Primality of a parent.}
Take a fully factored positive divisor $F$ of $n-1$, with $n\ge2$ and
$F^2\ge n$, and for each prime $p\mid F$ a witness $a$ with
$a^{n-1}\equiv1\pmod n$ and $\gcd(a^{(n-1)/p}-1,n)=1$. For a prime
$\ell\mid n$ the order of $a$ modulo $\ell$ divides both $n-1$ and
$\ell-1$ but not $(n-1)/p$, so it contains the full $p$-part of $n-1$;
running over the witnesses gives $F\mid\ell-1$. Every prime divisor of
$n$ thus exceeds $\sqrt n$, which excludes composite $n$. Brillhart,
Lehmer and Selfridge give this order argument for an even known factor
coprime to the cofactor, with the strict cutoff $F>\sqrt n$ (Theorem~4
and Corollary~1, p.~623 of~\cite{blsprimality1975}); the argument above
justifies the precise acceptance test used here.

\paragraph{Completing the small example.}
When $r=3$ the box treated the main case. If $\pi=\val{r3_q13}$, its
half-successor is $7$, and $\Phi(7)=3\cdot\val{r3_q19}$ and
$\Phi(\val{r3_q19})=3\cdot\val{r3_q127}$ force
$7,\val{r3_q19},\val{r3_q127}$. If $\pi=\val{r3_q61}$, its
half-successor is $\val{r3_half61}$, and
$\Phi(\val{r3_half61})=3\cdot\val{r3_q331}$, while the seed $3$
supplies $\val{r3_q13}$. If $\pi=\val{r3_q97}$, then
$7\mid(\val{r3_q97}+1)/2$, and the chain from $3$ supplies
$\val{r3_q13},\val{r3_q61}$. In each branch the three displayed primes
are non-special and $\equiv 1\pmod 3$.

\paragraph{Proofs of Theorems~\ref{thm:kernel} and~\ref{thm:main167}.}
A witness against either theorem supplies $N,\pi$ satisfying
$\mathrm{H}(r)$ in the specified range, and for each of the
\val{n_odd_primes} odd primes $r\le 167$ there is a certificate meeting
the conditions of Definition~\ref{def:cert}, stored as Lean data. For
$r\le 73$ the kernel proves, for each of the \val{n_submitted}, that the
Lean checker \texttt{T2.\allowbreak{}check\penalty5000{}Cert} accepts it: for \val{n_direct_kernel} by reducing the whole check directly, and
for $r=71$ by reducing its component checks one at a time and combining
them with the proved lemma \texttt{check\penalty5000{}Cert\_\allowbreak{}of\_\allowbreak{}parts}. The checker
accepts a certificate for $r\equiv 1\pmod 4$ only when its flag
\texttt{cited} is set, a flag recording that the proof needs the fact
that $r$ is not the special prime. For the \val{n_low_mod3} primes
$r\equiv 3\pmod 4$ up to $73$ the flag is unset, and the soundness
theorem \texttt{Opn.sound}, which requires it unset, gives the
exclusion. For the \valword{n_low_mod1} primes \val{low_mod1_list},
which are $1$ modulo $4$, \texttt{Opn.\allowbreak{}sound\_\allowbreak{}given} takes
\texttt{NotSpecial r} in place of the flag, and the proved
\texttt{not\penalty5000{}Special\_\allowbreak{}of\_\allowbreak{}prime} (Theorem~\ref{thm:kanold}) discharges it.
For $79$ and $83$ the kernel checks each case and the same soundness
theorem assembles them; both primes are $3$ modulo $4$, so the unset
flag suffices, and enumerating the primes between $73$ and $83$
completes Theorem~\ref{thm:kernel}. For the \val{n_external} primes
$89\le r\le167$ the kernel checks every condition of
Definition~\ref{def:cert} on a deduplicated form of the certificate, and
the proved soundness theorem \texttt{Opn.\allowbreak{}fast\penalty5000{}Cert\_\allowbreak{}sound} gives each
exclusion, using Theorem~\ref{thm:kanold} for every $r$, including the
\valword{n_high_mod1} primes \val{high_mod1_list} that are $1$ modulo
$4$; enumerating the primes from $89$ to $167$ completes
Theorem~\ref{thm:main167}. Neither theorem has an outstanding
certificate or number-theoretic hypothesis.\nolinebreak\hfill\qedsymbol

\Needspace{6\baselineskip}
\subsection{A forced divisor before the search}

\begin{proposition}\label{prop:companion}
Let $r\ge3$ be a prime. If $N$ is odd and perfect and has equal exponents $r-1$, then $r^{r-1}\Phi_r(r)$ divides $N$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:count}, $v_r(N)=r-1$. Since $r$ is a
non-special prime divisor, Lemma~\ref{lem:forced} gives $\Phi_r(r)\mid N$.
The geometric sum is $1$ modulo $r$, so the two divisors are coprime
and their product divides $N$.
\end{proof}

\begin{proposition}\label{prop:factor-residue}
Let $r\ge3$ be a prime. Some prime $q$ divides $\Phi_r(r)$ and satisfies $q\equiv1\pmod r$ and $q\not\equiv1\pmod{r^2}$.
\end{proposition}
\begin{proof}
The terms of degree at least two vanish modulo $r^2$, leaving
$\Phi_r(r)\equiv1+r\pmod{r^2}$. Every prime factor is $1$ modulo $r$
by Lemma~\ref{lem:phi}(a), since $r$ does not divide $\Phi_r(r)$.
If all were $1$ modulo $r^2$, multiplying them with their
multiplicities would give $1$ modulo $r^2$ as well.
\end{proof}

Together the propositions identify a prime divisor of any hypothetical
$N$ for which $r\mid q-1$ but $r^2\nmid q-1$, before any choice about
factorization or the special prime. At $r=3$ this prime is
$\Phi_3(3)=\val{r3_q13}$; at $r=79$ and $r=83$ the least prime factors
$\val{comp_q_a}$ of $\Phi_{79}(79)$ and $\val{comp_q_b}$ of
$\Phi_{83}(83)$ qualify.

\section{Computational Verification}\label{sec:computation}

\paragraph{Finding and replaying the certificates.} The Lean kernel
checks every certificate; the Python checkers below replay the files
for $79\le r\le167$ independently and are not part of the proof. The
kernel verified the hand-built certificate for $r=3$ (\texttt{Opn\penalty5000{}Certs.\allowbreak{}beta1\penalty5000{}Cert\_\allowbreak{}checked}). For each larger $r$, the search starts from $\Phi(r)$, factors
$\Phi(q)$ by trial division and the elliptic-curve method, records
primality witnesses, and branches when a parent congruent to $1$ modulo
$4$ could be special; checking the result requires no search. One
author wrote the first two checkers and had read the first before
writing the second. The first uses Python integers, Horner's rule for
$\Phi(q)$, and \texttt{math.gcd}. The second uses libmpdec at
\val{mpdec_digits} digits with rounding trapped, evaluates
$(q^r-1)/(q-1)$ by exact division, implements Euclid's algorithm and
tests perfect powers at prime exponents. Both follow the supplied
primality witnesses from each parent and visit only the Pocklington
records they need. The driver \texttt{certs/\allowbreak{}check\_\allowbreak{}all.py} verifies each
program's SHA-256 digest, and both programs accepted all
\val{n_cert_files} certificates for $79\le r\le167$; the transcript
records the input digest and outcome of all
\val{n_checker_runs} checks.

A separately authored Python checker accepted all \val{n_branches} cases
and rejected an omitted main branch and a false Fermat witness at
$r=167$. It shares the first checker's Python integer arithmetic for
cyclotomic sums, greatest common divisors and divisibility, uses
\texttt{gmpy2.\allowbreak{}powmod} for modular powers and \texttt{gmpy2.\allowbreak{}is\_\allowbreak{}power}
for perfect powers, and allows \val{rho_iters} iterations per Pollard
rho attempt. All \valword{n_checkers} checkers use the same mathematical
criteria, Python interpreter and JSON decoder.
Table~\ref{tab:certs} gives the counts that \texttt{compute.py} derives
from the certificate files.

\begin{table}[t]\papertablefit{2}
\centering
\caption{The \val{n_cert_files} certificates for $79\le r\le 167$: cases,
  parents and count of the main case against the $r+1$ needed,
  top-level Pocklington records, the
  digits of the largest counted number, and the first $12$ hexadecimal
  digits of its SHA-256 digest.}
\label{tab:certs}
{\sffamily\footnotesize
\setlength{\tabcolsep}{1.9pt}
\begin{tabular}{@{}rrrrrrrrl@{}}
\toprule
$r$ & $\beta$ & cases & par. & count & need & Poc.\ rec. & digits & SHA-256 \\
\midrule
\valtable{certs_table_rows}
\bottomrule
\end{tabular}}
\end{table}

\paragraph{The Lean library.} The \val{lean_files} Lean source files,
\texttt{Opn.lean} and those under \texttt{Opn/} (including \texttt{Opn/\allowbreak{}Sanity.lean}), use Lean and Mathlib
\val{lean_version}~\cite{lean4,mathlib2020}; the axiom inventory \texttt{Opn/\allowbreak{}axioms.out} covers
\val{lean_decls} public library declarations, while the axioms of the
\texttt{Opn.\allowbreak{}Sanity.\allowbreak{}*} checks are recorded separately in \texttt{Opn/\allowbreak{}receipt.json},
and both use only \texttt{propext},
\texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound}, with no
\texttt{sorry} and no \texttt{native\_\allowbreak{}decide}. For \val{n_direct_kernel}
of the \val{n_submitted} primes through $73$, \texttt{decide +kernel}
checks a whole certificate; for $r=71$ it checks the component terms
separately, and \texttt{check\penalty5000{}Cert\_\allowbreak{}of\_\allowbreak{}parts} combines them into
\texttt{T2.\allowbreak{}checkCert cert71 = true}. For the \val{n_cert_files} files
with $79\le r\le167$ the kernel checks \val{n_entries} counted entries in
\val{n_branches} cases, the \val{n_large_primes} Pocklington primality
records and all \val{n_parent_steps} ordered parent steps, so no
primality or factorization premise remains. For $89\le r\le167$ it
checks a weight-two entry $m$ by the Fermat test
$2^{m-1}\not\equiv1\pmod m$ and by a table of modular non-residues
showing that $m$, whose prime factors all exceed $2r$, is not $p^{e}$
with $p$ prime and $e\ge2$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Opn} ($3822$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4: 2 witnessed, 1 conditional (instance requires counterexample to odd perfect numbers with prime exponents odd or r-1).
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4: 2 witnessed, 1 conditional (instance requires counterexample to odd perfect numbers with prime exponents odd or r-1).
\item \textbf{All tracked proved claims:} $6$ of $10$ ($60\%$) proved in pure-kernel Lean~4: 2 witnessed, 2 hypothetical-constraint, 1 supporting, 1 conditional (instance requires counterexample to odd perfect numbers with prime exponents odd or r-1); $4$ written.
\item \textbf{Open-problem scope:} the open problem itself is not proved and not counted.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 6/6 exact (automated check only). Witnesses (Sanity.lean via Opn/receipt.json; Opn/axioms.out): 2 of 3 hypothesis-satisfiability checks and 2 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party). Computational receipt: committed replay recorded (not yet independently replayed by a third party).
\item \textbf{Pinned external scripts:} \texttt{check\_\allowbreak{}all.py} (SHA-256 \texttt{8e9b6fe0d5ce4592cca2c7141d3fac9fb9dbac6d0a3dc5c849a48f40999517ea}); \texttt{third\_\allowbreak{}check.py} (SHA-256 \texttt{a0141e21a20b81358ed85d5218f99299b609c086a4045d6f8411bae5afdf380f}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($4$ definitions ($2$ core + $2$ supporting), $6$ theorem signatures), $2$ of $3$ hypothesis-satisfiability checks and $2$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/odd-perfect-equal-exponents}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:kanold}: $r$ is never special & Lean (implication) & \texttt{Opn.\allowbreak{}not\penalty5000{}Special\_\allowbreak{}of\_\allowbreak{}prime} (conditional; instance requires counterexample to odd perfect numbers with prime exponents odd or r-1) \\
Theorem~\ref{thm:kernel}: The cases $3\le r\le 83$ & Lean Kernel & \texttt{Opn.\allowbreak{}no\_\allowbreak{}odd\_\allowbreak{}perfect\_\allowbreak{}equal\_\allowbreak{}exponents\_\allowbreak{}all\_\allowbreak{}primes\_\allowbreak{}le\_\allowbreak{}83} \\
Theorem~\ref{thm:main167}: The cases $89\le r\le 167$ & Lean Kernel & \texttt{Opn.\allowbreak{}no\_\allowbreak{}odd\_\allowbreak{}perfect\_\allowbreak{}equal\_\allowbreak{}exponents\_\allowbreak{}89\_\allowbreak{}to\_\allowbreak{}167} \\
Lemma~\ref{lem:phi}: Values of $\Phi$ & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Opn.\allowbreak{}prime\_\allowbreak{}dvd\_\allowbreak{}geom}) \\
Lemma~\ref{lem:forced}: Forced divisors & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Opn.\allowbreak{}geom\_\allowbreak{}dvd}) \\
Lemma~\ref{lem:rdivN}: $r$ divides $N$ & Lean Kernel & \texttt{Opn.\allowbreak{}r\_\allowbreak{}dvd} \\
Proposition~\ref{prop:count}: At most $r-1$ & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Opn.\allowbreak{}count\_\allowbreak{}le}) \\
Theorem~\ref{thm:soundness}: Soundness & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Opn.\allowbreak{}sound\_\allowbreak{}given}) \\
Proposition~\ref{prop:companion}: Forced geometric divisor & Lean Kernel & \texttt{Equal\penalty5000{}Exponent\penalty5000{}Companion.\allowbreak{}forced\penalty5000{}Divisor} \\
Proposition~\ref{prop:factor-residue}: First-power prime factor & Lean Kernel & \texttt{Equal\penalty5000{}Exponent\penalty5000{}Companion.\allowbreak{}prime\penalty5000{}At\penalty5000{}First\penalty5000{}Power} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}\label{sec:prior}

The historical exclusions in Table~\ref{tab:prior} concern a fixed
common half-exponent $\beta$: Steuerwald's condition is that at least one
ordinary exponent be at least four~\cite{steuerwald1937}, Kanold excludes
the all-four case in Section IV of~\cite{kanold1941}, Hagis and McDaniel
exclude the all-six case~\cite{hagismcdaniel1972}, and the subsequent
theorem of McDaniel and Hagis also excludes $\beta=12,17,24,62$, for
which $2\beta+1$ is composite~\cite{mcdanielhagis1975}. For unequal
exponents, Hagis and McDaniel (p.~13 of~\cite{hagismcdaniel1972}) credit
McDaniel~\cite{mcdaniel1970} with the case where $3$ divides every
$2\beta_i+1$, which Yamada states as $\beta_i\equiv1\pmod3$ for all $i$
(p.~303 of~\cite{yamada2005}), and Brown's Theorem~2 excludes the class
in which $5$ divides every $2\beta_i+1$~\cite{brown2015}. The latter
also follows from the mixed sieve of Fletcher, Nielsen and
Ochem~\cite{fno2012}: if each $2\beta_i+1$ is divisible by $3$ or $5$,
their Section~6 excludes $5\mid N$, while if all are divisible by $5$,
Kanold's theorem forces $5\mid N$. At prime $2\beta+1$ these two uniform
classes reach only $r=3$ and $r=5$. In a distinct exponent regime,
Ochem and Zelinsky~\cite{ochemzelinsky2026} study odd perfect numbers
whose non-special exponents are all $2$ except one, proving that the
exceptional component is $3^q$ with $q\ge 23\cdot 10^9$ (Theorem~1,
p.~1).

The listed results cover \valword{n_printed} of our \val{n_odd_primes}
primes, and the remaining \val{n_remaining} include $r=19$ and $31$.
Cohen and Williams (p.~73) describe unsuccessful attempts at
$\beta=9,15,20,21,23$~\cite{cohenwilliams1985}, while their Theorem~1
states all five of their exclusions and Section~3 prints the chains for
$\beta=6,11$. Brown's historical summary excepts $\beta=9$ from its list
through $14$~\cite{brown2015}. Gallardo and Rahavandrainy say on p.~1
that all cases below $\beta=20$ are resolved~\cite{gallardo2011}, but
their list omits $9$ and $15$, and both Theorems 1.1 and 1.2 there fix
the special prime as $5$, so neither excludes those two values for an
arbitrary special prime.

\paragraph{Limits of the comparison.}
We read \valratio{refs_read} cited works in full. McDaniel's 1970
article is paywalled: its bibliographic metadata is verified, and its
result is attributed through Hagis and McDaniel (p.~13
of~\cite{hagismcdaniel1972}) and Yamada (p.~303 of~\cite{yamada2005}).
McDaniel and Hagis formulate the general conjecture in Section~7
of~\cite{mcdanielhagis1975}. Yamada improves Kanold's fourth-power
divisibility to $t^5\mid N$ for a common divisor $t$ of all
$2\beta_i+1$ (Theorem~1 of~\cite{yamada2023}); under the narrower
equal-exponent, prime-parameter hypothesis,
Proposition~\ref{prop:companion} gives $r^{r-1}\mid N$, which implies the
fifth-power bound directly for $r\ge7$.

\paragraph{Beyond the range.}
The next prime is \val{next_prime}, corresponding to
$\beta=\val{next_beta}$. A main branch of the present kind would need a
weight of at least \val{next_weight} and a successful exceptional branch
for every eligible parent. The general equal-exponent conjecture,
including composite $2\beta+1$ outside the known classes, and the
existence of odd perfect numbers remain open.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The manuscript, certificates, checkers, exact-arithmetic script, and replay
instructions accompany this draft; the Lean target \texttt{Opn} holds every
proof and \texttt{Opn/\allowbreak{}Verify.lean} prints its axiom inventory. The Palomar
package compares \val{n_compared} statements (three main theorems, the ranges
$r\le73$ and $r\le167$, and three predicate examples) using mechanical Lean
checking and automated editorial review. AI systems generated and checked the
proofs and manuscript. No human mathematician has yet refereed the proof.

\end{document}